\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsfonts,amscd,amsthm}
\usepackage{mathrsfs}
\usepackage{stmaryrd}
\usepackage[all,cmtip]{xy}
\usepackage{enumerate}
\usepackage{latexsym}
\usepackage{marvosym}
\usepackage{xcolor}
\usepackage{tikz-cd}
\usepackage[numbers,square]{natbib}
\usepackage{hyperref}
\hypersetup{
  pdfauthor={Rui Chen},
  pdftitle={Unramified multiplicity one spherical pairs},
  hidelinks
}

\title{Unramified multiplicity one spherical pairs}
\author{Rui Chen}
\email{rchen69@jhu.edu}
\date{}
\subjclass[2020]{Primary 22E50; Secondary 14M27, 11F27}
\keywords{Spherical varieties, unramified representations,
  multiplicity one, Weil representations}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{axiom}[theorem]{Axiom}
\newtheorem{assumption}[theorem]{Assumption}

\newtheorem{statement}[theorem]{Statement}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{question}[theorem]{Question}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand\be            {\begin{equation}}
\newcommand\ee            {\end{equation}}
\newcommand\bnu           {\begin{enumerate}}
\newcommand\enu           {\end{enumerate}}

\newcommand{\pf}{\begin{proof}}
\newcommand{\epf}{\end{proof}}

\newcommand\Cb            {\mathbb{C}}

\newcommand\Gb            {\mathbb{G}}

\newcommand\Wb            {\mathbb{W}}

\newcommand\w             {\omega}

\newcommand\Gg            {\mathfrak{g}}

\newcommand\oo            {\mathfrak{o}}

\newcommand\GG            {\textbf{G}}
\newcommand\XX            {\textbf{X}}
\newcommand\BB            {\textbf{B}}
\newcommand\HH            {\textbf{H}}
\newcommand\YY            {\textbf{Y}}
\newcommand\PP            {\textbf{P}}

\newcommand\UU            {\textbf{U}}

\newcommand\LL            {\textbf{L}}

\newcommand\AAA           {\textbf{A}}

\newcommand\Sr            {\mathcal{S}}

\newcommand\Hcal          {\mathcal{H}}
\newcommand\Gcal          {\mathcal{G}}

\begin{document}

\begin{abstract}
Let $p$ be an odd prime and let $k$ be a finite extension of
$\mathbb Q_p$. We study the distinction between multiplicity
one for unramified representations and multiplicity one for irreducible
unitary representations. We prove that $(\GG_{2},\textbf{SL}_{3})$
has the former property but not the latter. The unramified assertion
uses spherical functions and the spherical Hecke module. For the failure
of multiplicity one, we use Weil representations and theta lifting to
obtain an irreducible unitarizable representation with at least two
independent $\textbf{SL}_{3}(k)$-invariant linear forms.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:introduction}

Throughout this paper, $p$ is an odd prime and $k$ is a finite
extension of $\mathbb Q_p$. Write $\oo$ for its ring of integers,
$\varpi$ for a uniformizer, and $\mathbb F_q$ for its residue field,
where $q=p^f$. No assumption on the ramification of $k/\mathbb Q_p$
is imposed.
Let $\GG$ be a split connected reductive group over $k$, with a Borel
subgroup $\BB$ and a maximal split torus $\AAA\subset\BB$. Fix a split
reductive model over $\oo$, and write
\[
G=\GG(k),\qquad B=\BB(k),\qquad A=\AAA(k),\qquad K=\GG(\oo).
\]
Thus $K$ is a hyperspecial maximal compact subgroup of $G$.
Let $\XX=\HH\backslash\GG$ be a homogeneous affine spherical variety,
and put $H=\HH(k)$ and $X=\XX(k)$. We distinguish $X$ from the orbit
$H\backslash G$ unless their equality has been established.

Unless otherwise stated, representations are smooth complex
representations. A smooth representation is called \emph{unitarizable}
if it admits a positive-definite invariant Hermitian form. For a
unitary representation $\Pi$ on a Hilbert space, $\Pi^\infty$ denotes
its space of smooth vectors.

The formulation of \cite[Conjecture 17.4.1]{sake2017} uses the following
multiplicity-one assumption.

\begin{assumption}\label{multiplicity-one}
For every irreducible unitary representation $\Pi$ of $G$, we have
\[
\dim\operatorname{Hom}_{G}(\Pi^\infty,C^\infty(X))\leq 1.
\]
\end{assumption}

\begin{definition}
We call $(\GG,\HH)$ a \emph{spherical pair of multiplicity one}
if Assumption~\ref{multiplicity-one} holds.
\end{definition}

This condition can be difficult to check. We therefore consider an
unramified analogue. A smooth representation $\pi$ of $G$ is
\emph{unramified} if $\pi^K\neq 0$.

\begin{definition}
We call $(\GG,\HH)$ a \emph{spherical pair of unramified multiplicity one}
if, for every irreducible unramified representation $\pi$ of $G$,
\[
\dim\operatorname{Hom}_{G}(\pi,C^\infty(X))\leq 1.
\]
\end{definition}

The latter definition includes nonunitarizable representations;
we do not infer a logical implication between these two conditions
merely from their definitions.

\begin{question}
Does unramified multiplicity one imply
Assumption~\ref{multiplicity-one}?
\end{question}

The pair $(\GG_{2},\textbf{SL}_{3})$ provides a negative answer.
More precisely, the main result is the following.

\begin{theorem}[Main result]\label{main-result}
Let $p$ be an odd prime and let $k$ be a finite extension of
$\mathbb Q_p$. Let $\GG_{2}$ be the split group of type $G_{2}$ over $k$, let
be its split subgroup $\HH=\textbf{SL}_{3}$, and put
$G=\GG_{2}(k)$ and $H=\textbf{SL}_{3}(k)$. 
\begin{enumerate}
\item For every irreducible unramified representation $\sigma$ of $G$,
\[
\dim\operatorname{Hom}_{H}(\sigma,\mathbb C)\leq 1.
\]
\item There is an irreducible unitarizable smooth representation $\pi$
of $G$ such that
\[
\dim\operatorname{Hom}_{H}(\pi,\mathbb C)\geq 2.
\]
\end{enumerate}
\end{theorem}

\section{Unramified multiplicity one criterion}\label{sec:unramified}

\subsection{Formula for spherical functions}

In this section, let $k$ be a $p$-adic local field of characteristic $0$. We recall a formula for spherical functions. 

Let $\XX$ be a homogeneous affine spherical $\GG$-variety.
Write $\mathring{\XX}$ for its open $\BB$-orbit,
$\mathcal X(\XX)$ for its lattice of rational $\BB$-eigencharacters,
and $\AAA_X$ for its associated Cartan quotient torus, as in
\cite[\S 2.1]{sake2013}. Put
\[
A_X=\AAA_X(k),\qquad
\Lambda_X=\operatorname{Hom}(\Gb_m,\AAA_X).
\]
We denote by $\Lambda_X^+$ the monoid of antidominant coweights and
by $A_X^+$ its inverse image in $A_X$. The identification of the
Cartan quotient with an orbit in $\XX$ is understood when writing
$xJ$ or $xK$ for $x\in A_X^+$.

Let $A^*$ and $A_X^*$ be the complex tori of unramified characters
of $A$ and $A_X$, respectively. Write $\Sigma_X$ for the set
of normalized simple spherical roots. Let $W$ be the Weyl group of $\GG$
and $W_X$ the little Weyl group of $\XX$. For a coweight
$\check\lambda$ and a corresponding unramified character $\chi$, set
$e^{\check\lambda}(\chi)=\chi(\check\lambda(\varpi))$.
We write $\Hcal(G,K)$ for the spherical Hecke algebra, with Haar
measure normalized by $\operatorname{vol}(K)=1$.

Let $\PP(\XX)$ be the parabolic stabilizing the open $\BB$-orbit
and let $\LL(\XX)$ be an adapted Levi subgroup.
We use the modular-character conventions of \cite[\S 1.7]{sake2013}:
$\delta=\delta_B$, $\delta_{P(X)}$ is the modular character of
$P(X)=\PP(\XX)(k)$, and $\delta_{(X)}$ is the modular character of
$B\cap\LL(\XX)(k)$. 
The symbol $\rho_{P(X)}$ denotes the half-sum of the roots in the
unipotent radical of $\PP(\XX)$, and $\check\rho$ denotes the
half-sum of the positive coroots of $\GG$.

We recall two of the hypotheses needed below:
\begin{axiom}\label{Cartan}
The set $A_{X}^{+}$ contains a complete set of representatives for the $K$-orbits on $X$. Moreover, elements of $A_{X}^{+}$ which map to distinct elements of $\Lambda^{+}_{X}$ belong to different $K$-orbits.
\end{axiom}

Denote $J\subset K$ the inverse image of $\BB(\mathbb{F}_{q})$ under the reduction map $\GG(\oo)\to \GG(\mathbb{F}_{q})$.
\begin{axiom}\label{Iwasawa}
For $x\in A_{X}^{+}$, we have $xJ\subset x\BB(\oo)$.
\end{axiom}

We record our assumptions as follows:
\begin{assumption}\label{spherical function}
We assume:
\begin{itemize}
    \item There is a single $B$-orbit in $\mathring{\XX}(k)$.
    \item Axioms~\ref{Cartan} and~\ref{Iwasawa} hold.
    \item The local-field and Fourier-transform conventions of
    \cite[\S 1.1 and \S 5.3]{sake2013} are valid for the formulas
    being used; any extension of those conventions is justified.
    \item The integral-model and measure hypotheses of
    \cite[\S 1.7]{sake2013}, including the integrality axiom in
    \cite[\S 2.2]{sake2013}, hold for the chosen models.
    \item We assume that for every $\YY$ Borel orbits of maximal rank and $\alpha$ a simple root, we have $(\YY,\alpha)$ is not of type $N$. 
\end{itemize}
\end{assumption}

With the normalization of \cite[Equation (6.2)]{sake2013},
the spherical functions admit the following expression.

\begin{theorem}[Spherical-function formula]\label{spherical-formula}
Under Assumption~\ref{spherical function}, for generic
$\chi\in A_X^*$ the corresponding spherical eigenfunctions satisfy
\[
\Omega_{\delta_{(X)}^{1/2}\chi}(x)
=\delta_{P(X)}^{-1/2}(x)
  \sum_{w\in W_X}B_w(\chi)\,{}^w\chi(x),
\qquad x\in A_X^+.
\]
Their Hecke eigencharacters are determined by the Satake parameters
$\delta_{(X)}^{1/2}\chi$. The rational functions
$B_w\in\mathbb C(A_X^*)$ satisfy the cocycle relation.
\end{theorem}

\subsection{Fourier normalization over a ramified local field}

\begin{lemma}\label{conductor-zero}
Let $k$ be any characteristic-zero nonarchimedean local field.
Choose a nontrivial additive character $\psi_0$ whose annihilator
of $\oo$ is $\oo$, and give $k$ the Haar measure $dx$ with
$\operatorname{vol}(\oo)=1$. Then $dx$ is self-dual. For an
unramified multiplicative character $\mu$, put
$u=\mu(\varpi)$ and $d^\times x=dx/|x|$. With Fourier kernel
$\psi_0(xy)$, one has, meromorphically in $\mu$,
\begin{equation}\label{tate-factor}
\mathcal F(\mu(x)d^\times x)
=\frac{1-q^{-1}u^{-1}}{1-u}\,
  \mu^{-1}(y)|y|\,d^\times y.
\end{equation}
In particular, the unramified type $U$ and split type $T$ Fourier
factors of \cite[Theorem 5.2.1]{sake2013} have the same form over
ramified extensions with these conventions.
\end{lemma}
\begin{proof}
Such a character always exists. More explicitly, if
$\mathfrak D_{k/\mathbb Q_p}=d\oo$ is the different and $\psi_p$
has conductor $\mathbb Z_p$, take
$\psi_0(x)=\psi_p(\operatorname{Tr}_{k/\mathbb Q_p}(d^{-1}x))$.
The inverse-different description of the trace-dual lattice shows
that the annihilator of $\oo$ is exactly $\oo$. Consequently the
Fourier transform of $1_{\oo}$ is $1_{\oo}$, and the specified
measure is self-dual.

For generic $\mu$, homogeneity determines the Fourier transform
up to the scalar in \eqref{tate-factor}. Pairing with $1_{\oo}$,
the two geometric series are
\[
\int_{\oo}\mu(x)d^\times x=\frac{1-q^{-1}}{1-u},\qquad
\int_{\oo}\mu^{-1}(x)dx
=\frac{1-q^{-1}}{1-q^{-1}u^{-1}}.
\]
They give the displayed scalar when $q^{-1}<|u|<1$;
meromorphic continuation gives the identity in general. The type
$U$ equations use this one-variable identity, and the split type
$T$ equation uses its product in two coordinates. Thus no factor
depending on the different remains once the character is normalized
as above. This addresses the simplifying convention in
\cite[\S 1.1 and \S 5.3]{sake2013}. 
\end{proof}

\subsection{Geometric data for the split pair}

In the remainder of this subsection, $\GG=\GG_2$ and
$\HH=\textbf{SL}_3$ is the standard split subgroup. Let $V_7$ be
the trace-zero subspace of the split octonion algebra, with
$q_7=-N$. In Zorn coordinates,
\[
q_7(t,u,w)=t^2+u_1w_1+u_2w_2+u_3w_3.
\]
We use the right action $v\cdot g=g^{-1}v$.

\begin{lemma}\label{quadric-orbit}
The orbit map identifies $\XX=\textbf{SL}_3\backslash\GG_2$ with
the affine quadric $\{q_7=1\}$. Moreover,
\[
\XX(k)=\textbf{SL}_3(k)\backslash \textbf{G}_2(k).
\]
\end{lemma}
\begin{proof}
The homogeneous-quadric identification is
\cite[Theorem 2.3.5(2) and its proof]{asok2019}.
Applied to trace-zero octonions of norm $-1$, it identifies the
geometric orbit of $v_0=\operatorname{diag}(1,-1)$ with this quadric;
its stabilizer is the standard $\textbf{SL}_3$.
Equivalently, $v\mapsto(1+v)/2$ identifies it with the quadric of
trace-one, norm-zero octonions. Thus the orbit map, defined over $k$,
is an isomorphism after extension to $\bar k$ and hence over $k$.

The fiber of $\textbf{G}_{2}\to \textbf{G}_{2}/\textbf{SL}_3$ over a $k$-point is an
$\textbf{SL}_3$-torsor. The exact sequence
\[
1\longrightarrow\textbf{SL}_3\longrightarrow\textbf{GL}_3
 \xrightarrow{\det}\Gb_m\longrightarrow1
\]
and Hilbert's Theorem 90 give $H^1(k,\textbf{SL}_3)=1$:
$\det:\mathrm{GL}_3(k)\to k^\times$ is surjective and
$H^1(k,\textbf{GL}_3)=1$. Every such fiber therefore has a $k$-point.
Passing from left to right quotients by inversion proves the assertion.
\end{proof}

Let $\alpha,\beta$ be the short and long simple roots and set
$\gamma=2\alpha+\beta$. The representation $V_7$ has highest weight
$\gamma$ and weights
\[
0,\quad\pm\alpha,\quad\pm(\alpha+\beta),\quad\pm\gamma,
\]
each with multiplicity one. Choose weight vectors $v_{-\gamma}$ and
$v_\gamma$ and a nonzero $c\in k$ so that
$x_*=v_{-\gamma}+cv_\gamma$ has $q_7(x_*)=1$.

\begin{lemma}\label{open-orbit-data}
The point $x_*$ belongs to the open $\BB$-orbit, and
\[
\BB_{x_*}=\check\beta(\Gb_m)\ltimes\UU_\beta.
\]
In particular, $\mathring{\XX}(k)$ is a single $B$-orbit.
Both $X$ and $\mathring{\XX}(k)$ admit the invariant measures
required in \cite[\S 1.7]{sake2013}.
\end{lemma}
\begin{proof}
The torus $\ker\gamma=\check\beta(\Gb_m)$ and the root subgroup
$\UU_\beta$ fix $x_*$. The positive-root operators for
\[
\alpha,\quad\alpha+\beta,\quad\gamma,\quad
3\alpha+\beta,\quad3\alpha+2\beta
\]
send $x_*$ to nonzero vectors of weights
$-(\alpha+\beta),-\alpha,0,\alpha,\alpha+\beta$, respectively.
Nonvanishing follows from the corresponding root strings in $V_7$.
Together with the tangent direction from $\AAA$, these give six
independent tangent vectors. Hence the orbit is open and its
stabilizer has dimension two.

The highest-weight linear function in $V_7^*$ is nonzero at $x_*$,
so the projection of this stabilizer to $\AAA$ lies in $\ker\gamma$.
Its unipotent kernel is connected in characteristic zero, has
dimension one, and contains $\UU_\beta$. This proves the asserted
equality of stabilizers, including connectedness. The stabilizer is
split solvable, so its first Galois cohomology is trivial; the
homogeneous-space exact sequence gives the assertion about $B$-orbits.

The groups $\textbf{G}_2(k)$ and $\textbf{SL}_3(k)$ are unimodular, so their
quotient has an invariant measure. For the open orbit, write
$S=\BB_{x_*}(k)$. On $\check\beta(t)$ the modular character of $S$
is $|t|^2$, since this torus acts on $\UU_\beta$ by $t^2$.
The modular character of $B$ has the same restriction, because
$2\rho=10\alpha+6\beta$ and
$\langle\check\beta,2\rho\rangle=2$. Thus
$\delta_B|_S=\delta_S$, which is the criterion for an invariant
measure on $S\backslash B$.
\end{proof}

The rank-one data are $\Sigma_X=\{\gamma\}$,
$W_X=\{1,w_\gamma\}$, and $\PP(\XX)=\PP_\beta$;
see \cite[\S 1.2, the $G_2$ entry]{sake2021}.
Here the subscript $\beta$ specifies the simple root of the Levi.
The spherical root is of split type $T$ for the split subgroup
$\textbf{SL}_3$ (see also \cite[\S 2.3]{sake2021}).
The Levi $\LL_\beta$ is adapted to $x_*$: its derived group fixes
both $v_\gamma$ and $v_{-\gamma}$. Consequently,
\begin{equation}\label{cartan-data}
\AAA_X=\AAA/\check\beta(\Gb_m),\qquad
\mathcal X(\XX)=\mathbb Z\gamma,\qquad
\Lambda_X=\mathbb Z\check\theta,
\end{equation}
where $\check\theta$ is the image of $\check\alpha$ and
$\langle\check\theta,\gamma\rangle=1$. In particular,
$\check\gamma=2\check\theta$ in $\Lambda_X$.
Furthermore,
\begin{equation}\label{modular-data}
\delta_{(X)}=|\beta|,\qquad
\rho_{P(X)}=\tfrac12(10\alpha+5\beta)=\tfrac52\gamma.
\end{equation}
These are statements over $k$. The integral assertions needed
for the spherical-function formula under our standing hypothesis
on $p$ are proved in Proposition~\ref{odd-integral-inputs}.

\begin{lemma}\label{unique-color}
There is a highest-weight linear function $f_\gamma\in V_7^*$ of
weight $\gamma$ such that $D=\{f_\gamma=0\}\subset\XX$ is the unique
color. Its valuation is $\check v_D=\check\theta$. The weights of
regular $\BB$-eigenfunctions on $\XX$ are exactly
$\mathbb Z_{\geq0}\gamma$.
\end{lemma}
\begin{proof}
We work over $\bar k$ for the geometric assertions. Let
$\mathcal H_n$ be the degree-$n$ harmonic polynomials for $q_7$.
The characteristic-zero harmonic decomposition gives
\[
\operatorname{Sym}^n(V_7^*)=
 \bigoplus_{j=0}^{\lfloor n/2\rfloor}q_7^j\mathcal H_{n-2j},
\qquad
\bar k[\XX]=\bigoplus_{n\geq0}\mathcal H_n.
\]
For completeness, this decomposition follows by repeatedly applying
the Laplacian $\Delta$: if $h$ is harmonic of degree $m$ and
$q_7$ is written as a sum of seven squares over $\bar k$, then
\[
\Delta(q_7^j h)=2j(2m+2j+5)q_7^{j-1}h.
\]
The displayed constants are nonzero for $j>0$.

The covector $f_\gamma$ is isotropic for the dual quadratic form:
its nonzero weight forces its pairing with itself to vanish.
Thus $f_\gamma^n$ is harmonic and generates a copy of the
irreducible highest-weight representation $V(n\gamma)$ in
$\mathcal H_n$. The Weyl dimension formula gives
\[
\dim V(n\gamma)
=\frac{(n+1)(n+2)(n+3)(n+4)(2n+5)}{120}
=\binom{n+6}{6}-\binom{n+4}{6}
=\dim\mathcal H_n,
\]
where binomial coefficients with upper entry less than $6$ are zero.
Hence $\mathcal H_n=V(n\gamma)$ and
$\bar k[\XX]^{\UU}=\bar k[f_\gamma]$.

Choose hyperbolic coordinates so that $f_\gamma=u_1$. The ring
\[
R=\bar k[t,u_1,u_2,u_3,w_1,w_2,w_3]/(q_7-1)
\]
is normal because the quadric is smooth. Its localization $R[u_1^{-1}]$
is a Laurent polynomial ring (eliminate $w_1$), and $u_1$ is prime:
\[
R/(u_1)=\bar k[t,u_2,u_3,w_1,w_2,w_3]
 /(t^2+u_2w_2+u_3w_3-1)
\]
is a domain. Nagata's localization criterion therefore makes $R$
a unique factorization domain. Also $R^\times=\bar k^\times$;
indeed its degree filtration has domain
$\operatorname{gr}R=\bar k[V_7]/(q_7)$, so degrees add under
multiplication of nonzero elements.

Every $\BB$-stable prime divisor is consequently defined by a prime
element $g$ whose line is $\BB$-stable, since the units are constant.
It is a $\BB$-eigenfunction and lies in $\bar k[f_\gamma]$.
The only prime eigenfunctions in that ring, up to scalar, are
$f_\gamma$ itself. Thus $D$ is the unique color, and its equation
is reduced, giving $v_D(f_\gamma)=1$.
The highest-weight line and this divisor are defined over the split
field $k$, so the description and valuation descend to $k$.
\end{proof}

\subsection{Integral orbits in odd residue characteristic}

We now verify the integral inputs over $R=\mathbb Z[1/2]$.
Thus every assertion in this subsection can be base-changed to
$\oo$ when its residue characteristic is odd. This gives an
explicit instance of the integral-chart approach to Cartan
decomposition in \cite[\S 2.3]{sake2012}.

Choose a Chevalley weight basis $e_1,\ldots,e_7$ of $V_{7,R}$
with respective weights
\[
\gamma,\quad\alpha+\beta,\quad\alpha,\quad0,\quad
-\alpha,\quad-(\alpha+\beta),\quad-\gamma.
\]
Write $v=\sum x_i e_i$. We use the normalization
\begin{equation}\label{matrix-quadratic}
q_7(v)=x_4^2+4(x_1x_7+x_2x_6+x_3x_5).
\end{equation}
It is an $R$-linear change of the Zorn coordinates above; all
scalings involved are powers of $2$. For transparency, the positive
root operators in this basis can be chosen as follows, where
$E_{ij}e_j=e_i$:
\begin{equation}\label{root-matrices}
\begin{aligned}
N_\alpha&=-E_{12}-E_{34}+2E_{45}+E_{67},&
N_\beta&=-E_{23}+E_{56},\\
N_{\alpha+\beta}&=E_{13}-E_{24}+2E_{46}-E_{57},&
N_\gamma&=E_{14}+E_{25}-E_{36}-2E_{47},\\
N_{3\alpha+\beta}&=-E_{15}+E_{37},&
N_{3\alpha+2\beta}&=E_{16}-E_{27}.
\end{aligned}
\end{equation}
Here $x_\rho(t)=\exp(tN_\rho)$; the exponential has degree at
most two. The negative simple operators are
\[
N_{-\alpha}=-E_{21}-2E_{43}+E_{54}+E_{76},\qquad
N_{-\beta}=-E_{32}+E_{65}.
\]
These are the usual highest-weight-$\gamma$ Chevalley operators.
Their brackets give the $G_2$ Cartan and Serre relations;
the remaining positive operators are obtained by the successive
root brackets. All displayed root-group matrices preserve
\eqref{matrix-quadratic}. The matrices and their quadratic terms
are integral; the computations below divide only by $2$, including
in residue characteristic $3$.

\begin{lemma}[An integral toroidal chart]\label{integral-chart}
Let
\[
\overline{\mathcal X}=
 \{[v:s]\in\mathbb P(V_{7,R}\oplus R):q_7(v)=s^2\},\qquad
\mathcal C=\overline{\mathcal X}\cap\{x_7\ne0\}.
\]
Put $c(s)=[e_7+(s^2/4)e_1:s]$. Then
\[
\mathbb A^1_R\times U_{P_\beta,R}\longrightarrow\mathcal C,
\qquad (s,u)\longmapsto c(s)\cdot u
\]
is an isomorphism. The open part $s\ne0$ is the integral open
$B$-orbit of $\mathcal X=\{q_7=1\}$.
\end{lemma}
\begin{proof}
The use of the right action replaces root parameters by those
of $u^{-1}$, an automorphism of the unipotent group. It therefore
suffices to check the left action. Apply, successively,
\[
x_\alpha(t_1),\ x_{\alpha+\beta}(t_2),\ x_\gamma(t_3),\
x_{3\alpha+\beta}(t_4),\ x_{3\alpha+2\beta}(t_5)
\]
to $e_7$. Matrix multiplication in \eqref{root-matrices} gives
\begin{equation}\label{chart-coordinates}
\begin{aligned}
x_7&=1,&x_6&=t_1,&x_5&=-t_2,\\
x_4&=2t_1t_2-2t_3,&x_3&=t_4-t_1t_3,&
x_2&=-t_1t_2^2-t_2t_3-t_5,\\
x_1&=-t_3^2+2t_1t_2t_3+t_2t_4+t_1t_5.
\end{aligned}
\end{equation}
The five equations for $x_6,x_5,x_4,x_3,x_2$ are triangular and
can be solved successively over $R$, dividing only by $2$.
The remaining coordinate is determined by $q_7=0$.
Since all positive root groups fix $e_1$, applying the same product
to $e_7+(s^2/4)e_1$ simply adds $s^2/4$ to $x_1$.
In the chart $x_7=1$, the equation $q_7=s^2$ determines $x_1$
uniquely; the other five coordinates and $s$ are free. This proves
the claimed isomorphism over $R$.

For $s\ne0$, rescale to the affine equation $q_7=1$.
The torus acts transitively on the invertible coordinate $s$,
since $\gamma$ is primitive, and $U_{P_\beta}$ acts transitively
on each fiber. The open orbit is consequently smooth and has
homogeneous geometric fibers over $R$.
\end{proof}

\begin{proposition}\label{integral-cartan}
If the residue characteristic of $k$ is odd, the Cartan and
Iwahori axioms hold. Explicit representatives are
\[
x_n=\varpi^{-n}e_7+\tfrac14\varpi^n e_1,
\qquad n\in\mathbb Z_{\geq0}.
\]
They correspond to $-n\check\theta\in\Lambda_X^+$.
\end{proposition}
\begin{proof}
The projective quadric $\overline{\mathcal X}$ is proper and
smooth over $\oo$. Every point $[v:1]$ of $X$ therefore has a
primitive integral representative $(v',s')$. Its reduction can
be moved to $\{x_7\ne0\}$ by an element of $G_2(\mathbb F_q)$
which lifts to $K$. Indeed, if any of the six nonzero-weight
coordinates is nonzero, a Weyl representative moves it to $x_7$.
If all six vanish, the reduction has $v'=x_4e_4$ and
$x_4^2=(s')^2$; hence $x_4\ne0$. A short-root element moves
this point to one with nonzero $x_7$: for example
$N_{-\gamma}e_4$ is a nonzero unit multiple of $e_7$ in odd
characteristic. Weyl representatives and these root elements
have integral lifts.

After this $K$-translation, Lemma~\ref{integral-chart} writes the
point as $c(s)\cdot u$ with $s\in\oo\setminus\{0\}$ and
$u\in U_{P_\beta}(\oo)$. The map
$\gamma:A(\oo)\to\oo^\times$ is surjective, because
$\langle\check\alpha,\gamma\rangle=1$. It removes the unit
part of $s$, leaving $s=\varpi^n$. Rescaling $c(\varpi^n)$ to
the affine chart gives $x_n$.

The integer $n$ is intrinsic: it is the valuation of the last
coordinate $s'$ of a primitive representative $(v',s')$.
The group $K$ preserves the lattice $V_7(\oo)\oplus\oo$ and
fixes the last coordinate. It preserves primitivity and hence
$n$. The representatives belong to distinct $K$-orbits.

For the Iwahori assertion, $J$ preserves $\mathcal C(\oo)$:
modulo $\varpi$ it acts through $B(\mathbb F_q)$, and this
chart is $B$-stable. If $c(s)j=c(s')u$ in the integral chart,
the unnormalized last coordinate is unchanged and the new
$x_7$ is a unit. Thus $s'/s\in\oo^\times$. Absorb that unit
by $A(\oo)$ and use $u\in U_{P_\beta}(\oo)$ to obtain
$x_nJ\subset x_nB(\oo)$. Finally, the torus action on the
affine representatives gives $x_n=x_0\check\alpha(\varpi^{-n})$,
which identifies their coweights as asserted.
\end{proof}

\begin{lemma}[The integral rank-one quotients]\label{integral-rankone}
Over $R$, the maximal-rank $B$-orbits in $\mathcal X$ are
\[
Y_0=\{x_7\ne0\},\quad
Y_1=\{x_7=0,\ x_6\ne0\},\quad
Y_2=\{x_7=x_6=0,\ x_5\ne0\}.
\]
Their dimensions are $6,5,4$. The remaining two $B$-orbits have
dimension $3$ and rank zero. The nontrivial links between
maximal-rank orbits are
\[
Y_0\overset{\alpha,U}{\longleftrightarrow}Y_1
\overset{\beta,U}{\longleftrightarrow}Y_2,
\qquad (Y_2,\alpha)\text{ is split type }T.
\]
The pair $(Y_0,\beta)$ is of type $G$. These descriptions and
the rank-one quotient isomorphisms hold over $R$, so the
integrality axiom of \cite[\S 2.2]{sake2013} holds over $\oo$
in odd residue characteristic.
\end{lemma}
\begin{proof}
The description of $Y_0$ is Lemma~\ref{integral-chart}.
For $Y_1$, apply successively the root elements for
$\beta,\alpha+\beta,\gamma,3\alpha+2\beta$, with parameters
$a,b,c,d$, to $e_6+\tfrac14e_2$. The resulting coordinates are
\[
x_7=0,\quad x_6=1,\quad x_5=a,\quad x_4=2b,\quad
x_3=-c,\quad x_2=\tfrac14-b^2+ac,\quad x_1=2bc+d.
\]
They give a triangular chart on the slice $x_6=1$; the torus
scales $x_6$ through the primitive character $\alpha+\beta$.
This proves that $Y_1$ is a smooth homogeneous $B$-scheme.

The $P_\alpha$-saturation of $Y_0$ is
$\{(x_7,x_6)\ne(0,0)\}$. Projection to $[x_7:x_6]$ identifies
its quotient by $\mathcal R(P_\alpha)$ with $\mathbb P^1_R$.
To check the fibers, on $x_7\ne0$ the ratio $x_6/x_7$ is the
first root coordinate in \eqref{chart-coordinates}; the other
four root groups lie in $U_{P_\alpha}$. The center of $L_\alpha$
scales the nonzero coordinate primitively:
\[
\langle\check\alpha+2\check\beta,\gamma\rangle=1.
\]
Thus the radical is transitive on each fiber. The other affine
chart is obtained using $n_\alpha$. This proves the quotient
isomorphism over $R$, not just on generic points.
The two Borel orbits on $\mathbb P^1_R$ give the first type $U$ link.

Likewise, the $P_\beta$-saturation of $Y_1$ is
$\{x_7=0,\ (x_6,x_5)\ne(0,0)\}$ and projection to $[x_6:x_5]$
gives $\mathbb P^1_R$. Use the preceding four-parameter chart,
with its first parameter now the $\beta$-coordinate, and
\[
\langle2\check\alpha+3\check\beta,\alpha+\beta\rangle=1.
\]
The other three root groups are in $U_{P_\beta}$, and $n_\beta$
supplies the other chart. This proves the second type $U$ link.

The $P_\alpha$-saturation of $Y_2$ is
$Z=\{x_7=x_6=0\}$. Its projection to $(x_3,x_4,x_5)$ has base
\[
Q_2=\{x_4^2+4x_3x_5=1\}
\]
and fibers with coordinates $(x_1,x_2)$. The radical root groups
for $\beta,\alpha+\beta,\gamma,3\alpha+\beta$ act on these
fibers by translations whose columns are
\begin{equation}\label{translation-matrix}
\begin{pmatrix}
0&x_3&x_4&-x_5\\
-x_3&-x_4&x_5&0
\end{pmatrix}.
\end{equation}
Its maximal minors generate the unit ideal: they include
$x_3x_5$ up to sign and $x_4^2+x_3x_5$, and
$x_4^2+4x_3x_5=1$. Hence the translations are surjective
locally over the base; the quotient is $Q_2$.
Under
\[
(x_3,x_4,x_5)\longmapsto
\begin{pmatrix}x_4&2x_3\\2x_5&-x_4\end{pmatrix},
\]
this is the split semisimple orbit with eigenvalues $1,-1$,
namely $T\backslash\mathrm{PGL}_2$ for a split torus $T$.
Its open Borel orbit is $x_5\ne0$ and the two boundary orbits
are $x_5=0,x_4=\pm1$. Their equations are reduced over $R$.
This proves the split type $T$ assertion and gives the two
remaining dimension-three, rank-zero orbits in $Z$.

Finally $P_\beta$ preserves $Y_0$, with trivial radical quotient,
giving type $G$. The displayed charts exhaust the strata and all
pairs of a maximal-rank orbit with a simple root. Their defining
equations, open conditions, and reduced boundary components
commute with base change and have no vertical components. This
also verifies the closure condition in the cited integrality axiom.
\end{proof}

\begin{proposition}\label{odd-integral-inputs}
For odd residue characteristic, $\XX=\textbf{SL}_3\backslash\GG_2$
satisfies Assumption~\ref{spherical function}.
\end{proposition}
\begin{proof}
The quotient model is the smooth affine quadric $q_7=1$ over
$\oo$, by \cite[Theorem 2.3.5 and its proof]{asok2019} and the
invertibility of $2$. Its open orbit has smooth homogeneous
special fiber by Lemma~\ref{integral-chart}; its $k$-points form
one $B$-orbit by Lemma~\ref{open-orbit-data}.
Proposition~\ref{integral-cartan} and
Lemma~\ref{integral-rankone} give the three orbit axioms.
There are no type $N$ links. The group is split and simply
connected, and the variety is affine and homogeneous.

The invariant measures were established in
Lemma~\ref{open-orbit-data}. They have compatible integral
normalizations: the smooth quotient of the Chevalley models by
$\textbf{SL}_3$ has an invariant integral top form, since the
determinant character of the stabilizer on the tangent quotient
is trivial. The root charts above and the adjacent-orbit
factorizations of \cite[\S 3.3]{sake2013} choose the remaining
forms up to units. Root coordinates have additive measure
$\operatorname{vol}(\oo)=1$, and the common scalar may be fixed
by $\operatorname{vol}(x_0J)=1$. Lemma~\ref{conductor-zero}
supplies the Fourier convention for every ramification degree.
\end{proof}

\subsection{An unramified multiplicity one criterion}

We formulate a criterion for varieties with a single spherical root
of split type $T$, and apply it to $(\GG_{2},\textbf{SL}_{3})$.
For $G_2$, let $\alpha$ and $\beta$ be the short and long simple
roots, respectively. The symbol $\check\theta$ denotes the valuation
of the color appearing in the Brion path below.

\begin{statement}\label{spherical-root}
Let $\Gg$ be a Brion path for the simple spherical reflection
$\w_\gamma$, where $\gamma$ is a normalized spherical root of
split type $T$. Let
$\check\theta\in\operatorname{Hom}(\mathcal X(\XX),\mathbb Z)$
be the valuation defined by the color in this path. Then
$\langle\check\theta,\gamma\rangle=1$ and
\begin{equation}\label{Bw}
\begin{aligned}
B_{\w_\gamma}(\chi)
={}&-e^{\check\gamma}(\chi)\,
\frac{1-q^{-\langle\check\theta,\rho_{P(X)}\rangle}
              e^{-\check\theta}(\chi)}
     {1-q^{\langle\check\theta,\rho_{P(X)}\rangle
               -\langle\check\rho,\gamma\rangle}
              e^{\check\theta}(\chi)}
\\
&\quad\times
\frac{1-q^{\langle\check\theta,\rho_{P(X)}\rangle
               -\langle\check\rho,\gamma\rangle}
              e^{\w_\gamma\check\theta}(\chi)}
     {1-q^{-\langle\check\theta,\rho_{P(X)}\rangle}
              e^{-\w_\gamma\check\theta}(\chi)}.
\end{aligned}
\end{equation}
\end{statement}

\begin{lemma}\label{shifted-torus}
For $\eta=\delta_{(X)}^{1/2}\chi$ and
$z=e^{\check\theta}(\chi)$, the shifted Cartan torus satisfies
\[
e^{\check\alpha}(\eta)=q^{3/2}z,\qquad
e^{\check\beta}(\eta)=q^{-1}.
\]
\end{lemma}
\begin{proof}
By \eqref{cartan-data}, $\check\alpha$ maps to $\check\theta$
and $\check\beta$ maps to zero. Thus
$\chi(\check\alpha(\varpi))=z$ and
$\chi(\check\beta(\varpi))=1$. By \eqref{modular-data},
$\delta_{(X)}^{1/2}=|\beta|^{1/2}$. Finally,
\[
\langle\check\alpha,\beta\rangle=-3,\qquad
\langle\check\beta,\beta\rangle=2,\qquad |\varpi|=q^{-1},
\]
which gives the two factors $q^{3/2}$ and $q^{-1}$.
\end{proof}

\begin{proposition}\label{spherical-root1}
Assume that the residue characteristic is odd.
Statement~\ref{spherical-root} holds for $\XX=\textbf{SL}_{3}\backslash \GG_{2}$ and its type $T$ spherical root $\gamma=2\alpha+\beta$.
\end{proposition}

\pf

We first calculate $B_{\w_{\gamma}}(\chi)$ from the expression given in Statement~\ref{spherical-root}. We have $\langle \check{\theta},\gamma\rangle=1$ and $\rho_{P(X)}=\frac{5}{2}\gamma$, hence
\[\langle \check{\theta},\ \rho_{P(X)} \rangle=\langle \check{\theta},\frac{5}{2}\gamma \rangle=\frac{5}{2} \]
and $\langle \check{\rho},\gamma \rangle=\langle \check{\rho},2\alpha+\beta \rangle=2\langle \check{\rho},\alpha\rangle+\langle \check{\rho},\beta \rangle=3$.

We put $z=e^{\check{\theta}}(\chi)=\chi(\check{\theta}(\varpi))$ here $\check{\theta}$ is viewed as a cocharacter of $A_{X}$, then $\w_{\gamma}\check{\theta}=-\check{\theta}$, we have $e^{\w_{\gamma}\check{\theta}}(\chi)=z^{-1}$. From $\check{\gamma}=2\check{\theta}$, we get $e^{\check{\gamma}}(\chi)=z^{2}$.

Hence the right hand side of \eqref{Bw} is
\[    -z^{2}\frac{1-q^{-\frac{5}{2}}z^{-1}}{1-q^{-\frac{1}{2}}z}\frac{1-q^{-\frac{1}{2}}z^{-1}}{1-q^{-\frac{5}{2}}z}  \]

To verify the cocycle, consider the reduced expression
$w_\gamma=s_\alpha s_\beta s_\alpha s_\beta s_\alpha$ and the
following Brion path, established over $\oo$ in
Lemma~\ref{integral-rankone}:
\[
\begin{aligned}
\mathring X&\xrightarrow{(\alpha,U)}Y_1
 \xrightarrow{(\beta,U)}Y_2
 \xrightarrow{(\alpha,T)}Y_2\\
 &\xrightarrow{(\beta,U)}Y_1
 \xrightarrow{(\alpha,U)}\mathring X.
\end{aligned}
\]
Put $\eta=\delta_{(X)}^{1/2}\chi$. The cocycle relation is
\[
b^{Y}_{w_1w_2}(\eta)
=b^{{}^{w_2}Y}_{w_1}({}^{w_2}\eta)b^{Y}_{w_2}(\eta).
\]
With $w=w_\gamma$, this gives
\[
\begin{aligned}
b_w(\eta)
={}&b_{s_\alpha}(\eta)\,
 b_{s_\beta}^{Y_1}({}^{s_\alpha}\eta)\\
&\times b_{s_\alpha}^{Y_2}({}^{s_\beta s_\alpha}\eta)\,
 b_{s_\beta}^{Y_2}({}^{s_\alpha s_\beta s_\alpha}\eta)\\
&\times b_{s_\alpha}^{Y_1}({}^{s_\beta s_\alpha s_\beta s_\alpha}\eta).
\end{aligned}
\]
Here are compatible representatives. Put $v_0=e_4$ and identify
the $\alpha$-string with trace-zero $2\times2$ matrices as in
Lemma~\ref{integral-rankone}. The element
\[
g_\alpha=\begin{pmatrix}1&-1/2\\1&1/2\end{pmatrix}
\in\mathrm{SL}_2(\oo)
\]
takes $\operatorname{diag}(1,-1)$ to
$\begin{pmatrix}0&1\\1&0\end{pmatrix}$ by conjugation.
Thus $\xi_2=g_\alpha v_0=\tfrac12(e_3+e_5)$ lies in $Y_2$.
For integral Chevalley Weyl representatives, take
\[
\xi_1=\xi_2\cdot n_\beta,\qquad
\xi_0=\xi_1\cdot n_\alpha.
\]
For the choices $n_\rho=x_\rho(1)x_{-\rho}(-1)x_\rho(1)$,
the displayed matrices give
\[
\xi_1=\tfrac12(e_2+e_6),\qquad
\xi_0=\tfrac12(e_1+e_7).
\]
They lie in $Y_1$ and $Y_0$, respectively, and
$\xi_0=x_0\check\alpha(1/2)$ for the base point in
Proposition~\ref{integral-cartan}. Thus the two open-orbit
normalizations differ by an element of $A(\oo)$.
These are the compatible base
points for the type $U$ links in \cite[\S 3.3]{sake2013};
changing any root coordinate or eigenfunction by a unit has no
effect on the unramified factors.

We now use the root system and the local equations of
\cite[Theorem 5.2.1]{sake2013}. In the basis
$(\check\alpha,\check\beta)$, the simple reflections act by
\[
s_\alpha(a,b)=(-a+b,b),\qquad
s_\beta(a,b)=(a,3a-b).
\]
For the five successive factors in the displayed cocycle product,
the coroot pulled back to the original character and its value are
\[
\begin{array}{c|c|c}
\text{factor}&\text{pulled-back coroot}&\text{value on }\eta\\ \hline
1&\check\alpha&q^{3/2}z\\
2&\check\alpha+\check\beta&q^{1/2}z\\
3&2\check\alpha+3\check\beta&z^2\\
4&\check\alpha+2\check\beta&q^{-1/2}z\\
5&\check\alpha+3\check\beta&q^{-3/2}z
\end{array}
\]
If $x$ is the value of the relevant simple coroot, the type $U$
formulas simplify to
\[
b_{\mathrm{lower}}(x)=\frac{1-q^{-1}x^{-1}}{1-x},
\qquad
b_{\mathrm{raise}}(x)=\frac{1-x^{-1}}{1-q^{-1}x}.
\]
Consequently the four type $U$ factors are
\[
\begin{array}{c|c}
1&\displaystyle\frac{1-q^{-5/2}z^{-1}}{1-q^{3/2}z}\\[6pt]
2&\displaystyle\frac{1-q^{-3/2}z^{-1}}{1-q^{1/2}z}\\[6pt]
4&\displaystyle\frac{1-q^{1/2}z^{-1}}{1-q^{-3/2}z}\\[6pt]
5&\displaystyle\frac{1-q^{3/2}z^{-1}}{1-q^{-5/2}z}
\end{array}
\]
It remains to calculate the middle factor from the split torus
quotient, rather than infer it from the final answer. Write
$U_P=U_{P_\alpha}$ and $H=\operatorname{Stab}(v_0)$.
The subgroup $H$ is generated by the long roots, so
\[
H\cap U_P=U_\beta U_{3\alpha+\beta}U_{3\alpha+2\beta}.
\]
Its determinant character on $A$ is the sum of these three roots,
\[
\zeta=6\alpha+4\beta.
\]
Since $\langle\check\alpha,\zeta\rangle=0$, this character
extends to $L_\alpha$. Conjugating the stabilizer by $g_\alpha$
therefore gives the same extended modular character
$\delta_{(U_P)_{\xi_2}}=|\zeta|$.

Let $\eta'={}^{s_\beta s_\alpha}\eta$. The coroot calculation gives
\[
e^{\check\alpha}(\eta')=z^2,\qquad
e^{\check\beta}(\eta')=q^{-1/2}z^{-1}.
\]
Since $\rho=5\alpha+3\beta$, the character used in the split
type $T$ formula is
\[
\lambda=\eta'\delta^{1/2}\delta_{(U_P)_{\xi_2}}^{-1}
=\eta'|{-\alpha-\beta}|.
\]
The extension of $\zeta$ to $L_\alpha$ makes this a genuine
character of the Cartan quotient of $Y_2$. More explicitly,
\[
e^{\check\alpha}(\lambda)=q^{-1}z^2,\qquad
e^{\check\beta}(\lambda)=q^{1/2}z^{-1},
\]
so it is trivial on
$\ker\alpha=(\check\alpha+2\check\beta)(\Gb_m)$.

The rank-one quotient has equation $x_4^2+4x_3x_5=1$.
Its two boundary divisors are $x_5=0,x_4=1$ and
$x_5=0,x_4=-1$. The eigenfunction $x_5$, of weight $\alpha$,
vanishes to order one on each. Thus both valuations are the
cocharacter $\check\theta_\alpha$ dual to $\alpha$.
The integral cocharacter $-\check\beta$ maps to
$\check\theta_\alpha$, because
$\langle-\check\beta,\alpha\rangle=1$. Hence both evaluations
in the split type $T$ formula are, without choosing a square root,
\[
e^{\check v_D}(\lambda)=e^{\check v_{D'}}(\lambda)
=e^{-\check\beta}(\lambda)=q^{-1/2}z.
\]
The two divisors are distinct and reduced over $\oo$, and
$g_\alpha$ is integral with determinant one. Together with
Lemma~\ref{conductor-zero} and the compatible integral forms,
this checks the normalization as well as the valuations.
Theorem 5.2.1 of \cite{sake2013} now gives
\begin{equation}\label{middle-factor}
b_{s_\alpha}^{Y_2}({}^{s_\beta s_\alpha}\eta)
=\left(\frac{1-q^{-1/2}z^{-1}}{1-q^{-1/2}z}\right)^2.
\end{equation}
Multiplying all five factors yields
\[
b_{w_\gamma}(\eta)
=z^{-4}
 \frac{1-q^{-5/2}z^{-1}}{1-q^{-1/2}z}
 \frac{1-q^{-1/2}z^{-1}}{1-q^{-5/2}z}.
\]

This multiplication is an identity of rational functions, so no
exclusion of special values of $z$ is being asserted at this step.
Finally, $w_\gamma$ fixes $\check\beta$ and inverts precisely the
five positive coroots in the table. Their sum is
$6\check\alpha+9\check\beta$, whose image in $\Lambda_X$ is
$6\check\theta$. Thus the normalization in
\cite[Equation (6.1)]{sake2013} is
\[
\prod_{\substack{\check\nu\in\check\Phi^+\\w_\gamma\check\nu<0}}
 (-e^{\check\nu}(\chi))=-z^6,
\]
and gives the required expression
\[
B_{w_\gamma}(\chi)
=-z^2\frac{1-q^{-5/2}z^{-1}}{1-q^{-1/2}z}
       \frac{1-q^{-1/2}z^{-1}}{1-q^{-5/2}z}.
\]
This is exactly \eqref{Bw}, and proves the proposition.

\epf

\begin{remark}
Theorem 6.3.2 of \cite{sake2013} assumes that the Levi subgroup
$\LL_\gamma=\LL_{\operatorname{supp}(\gamma)}$ is classical.
That hypothesis does not hold here, since
$\operatorname{supp}(\gamma)=\{\alpha,\beta\}$ and
$\LL_\gamma$ is of type $G_2$. Consequently, the explicit verification
above is needed to justify Statement~\ref{spherical-root} in this case.
\end{remark}

Following \cite[\S 7.1]{sake2013}, let $\Theta$ be the
$W_X$-invariant multiset of triples $(\check\theta,\sigma,r)$
generated by the virtual weighted colors and closed under
$\check\theta\mapsto-\check\theta$. Here
$\check\theta\in\operatorname{Hom}(\mathcal X(\XX),\mathbb Z)$,
$\sigma\in\{+1,-1\}$, and $r\in\frac12\mathbb Z$.
Let $\Theta^+$ consist of those triples for which
$\langle\check\theta,\eta\rangle\geq0$ for every weight $\eta$
of a regular $\BB$-eigenfunction on $\XX$. Write
$\check\theta>0$ for membership in $\Theta^+$ and
$\check\theta<0$ if the triple with first component $-\check\theta$
belongs to $\Theta^+$.

\begin{statement}\label{virtual-color}
For every $(\check{\theta},\sigma,r)\in \Theta$, we have either $\check{\theta}>0$ or $\check{\theta}<0$. For every $\gamma\in \Sigma_{X}$, the set $\{ (\check{\theta},\sigma,r)\in \Theta^{+}\ |\ \w_{\gamma}\check{\theta}<0 \}$ consists precisely of the virtual weighted colors belonging to $\gamma$.
\end{statement}

\begin{remark}
This statement is conjectured for homogeneous affine spherical varieties in \cite[\S 7.1]{sake2013}.
\end{remark}

\begin{proposition}\label{virtual-color1}
Statement~\ref{virtual-color} holds for the set of virtual weighted colors for $\XX=\textbf{SL}_{3}\backslash \GG_{2}$.
\end{proposition}

\pf

By Lemma~\ref{unique-color}, $D=\{f_\gamma=0\}$ is the unique
color and $\check v_D=\check\theta$. Any Brion path for the unique
spherical reflection has a codimension-one orbit on its first
descent from the open orbit. Its closure must therefore be $D$.
Thus $D$ is relevant and belongs to $\gamma$. The compatible
representatives used to calculate the cocycle are given in
Proposition~\ref{spherical-root1}.

Apply the definition of virtual weighted colors in
\cite[\S 7.1]{sake2013}. The actual color supplies
$(\check\theta,+,5/2)$ by \eqref{modular-data}. Since $\gamma$ is
of split type $T$, the definition requires one additional element,
with triple
\[
(-w_\gamma\check\theta,+,
 \langle\check\rho,\gamma\rangle-
 \langle\check\theta,\rho_{P(X)}\rangle)
=(\check\theta,+,1/2).
\]
There are no other colors or spherical roots. These two distinct
triples already satisfy the defining requirements, and the definition
is minimal, so the list is complete. Its $W_X$-invariant closure is
\[
\Theta=\{(\check\theta,+,5/2),(\check\theta,+,1/2),
          (-\check\theta,+,5/2),(-\check\theta,+,1/2)\}.
\]
The regular eigenweights are exactly $\mathbb Z_{\geq0}\gamma$
by Lemma~\ref{unique-color}. Hence
\[
\Theta^+=\{(\check\theta,+,5/2),(\check\theta,+,1/2)\}.
\]
Every element of $\Theta$ is either positive or negative, and
$w_\gamma$ takes both positive elements to negative ones. Both
positive elements belong to $\gamma$, which proves the statement.

\epf

We consider the restriction map induced by the shifted Cartan torus:
\begin{equation}\label{res}  \operatorname{Res}:\ \ \ \Cb[A^{*}]^{W}\longrightarrow \Cb[\delta^{1/2}_{(X)}A_{X}^{*}]^{W_{X}}
\end{equation}

\begin{proposition}\label{surj}
The restriction map is surjective for $\XX=\textbf{SL}_{3}\backslash \GG_{2}$.
\end{proposition}

\pf
We define $z\in \Cb[\delta^{1/2}_{(X)}A_{X}^{*}]$ via
\[  z(\eta)=e^{\check{\theta}}(\chi),\ \ \ \eta=\delta^{1/2}_{(X)}\chi   \]
Since $\AAA_{X}$ is a one-dimensional torus, we have
\[  \Cb[\delta^{1/2}_{(X)}A^{*}_{X}]\cong \Cb[z,z^{-1}]  \]
and $\Cb[\delta^{1/2}_{(X)}A_{X}^{*}]^{W_{X}}\cong \Cb[z+z^{-1}]$.

The Weyl orbit of $\check{\beta}$ is
\[  W\check{\beta}=\{ \pm \check{\beta},\ \pm(\check{\alpha}+\check{\beta}),\ \pm(\check{\alpha}+2\check{\beta}) \}  \]
Hence the orbit sum
\[ F=e^{\check{\beta}}+e^{-\check{\beta}}+e^{\check{\alpha}+\check{\beta}}+e^{-\check{\alpha}-\check{\beta}}+e^{\check{\alpha}+2\check{\beta}}+e^{-\check{\alpha}-2\check{\beta}}   \]
is $W$-invariant. Lemma~\ref{shifted-torus} gives its
restriction to the shifted torus.

Using these restrictions, we obtain
\[  \operatorname{Res}(F)=q+q^{-1}+(q^{1/2}+q^{-1/2})(z+z^{-1})  \]
and hence
\[  \operatorname{Res}(\frac{F-(q+q^{-1})}{q^{1/2}+q^{-1/2}})=z+z^{-1}  \]
We conclude $\operatorname{Res}$ is surjective.

\epf

\begin{theorem}[A rank-one unramified multiplicity-one criterion]
\label{uniform}
Let $\XX$ be a homogeneous affine spherical variety with a
$G$-invariant measure. Assume Assumption~\ref{spherical function}
and the eigenfunction formula of Theorem~\ref{spherical-formula}
with its stated normalization. Suppose that
$\mathcal X(\XX)=\mathbb Z\gamma$, where $\gamma$ is a normalized
spherical root of split type $T$, and that
Statement~\ref{spherical-root} holds. If the restriction map
\eqref{res} is surjective, then every irreducible unramified
representation $\pi$ satisfies
\[
\dim\operatorname{Hom}_{G}(\pi,C^\infty(X))\leq1.
\]
\end{theorem}
\begin{proof}
Here is a direct rank-one proof of the Hecke-module step underlying
\cite[Theorem 8.0.2 and Corollary 8.0.4]{sake2013}.
Let $\check\theta$ be dual to $\gamma$ and put
\[
r=\langle\check\theta,\rho_{P(X)}\rangle,\quad
s=\langle\check\rho,\gamma\rangle,\quad
a=q^{-r},\quad b=q^{r-s}.
\]
In particular $ab=q^{-s}\ne1$, since $s>0$. Write
$z=e^{\check\theta}(\chi)$ and $\eta=\delta_{(X)}^{1/2}\chi$.
The spherical coroot is $2\check\theta$, and the assumed cocycle is
\[
B(z)=-z^2\frac{(1-a z^{-1})(1-b z^{-1})}
                       {(1-a z)(1-b z)}.
\]
Set
\[
d(z)=\frac{1-z^2}{(1-a z)(1-b z)}.
\]
Then $B(z)=d(z)/d(z^{-1})$. By the Cartan axiom, the $K$-orbits
are indexed by $x_n=x_{-n\check\theta}$, $n\geq0$. Dividing
the eigenfunction formula by $d(z)$ gives
\begin{equation}\label{rankone-polynomials}
\frac{\Omega_\eta(x_n)}{d(z)}
=\delta_{P(X)}^{-1/2}(x_n)Q_n(z),
\end{equation}
where
\[
Q_n(z)=
\frac{z^{-n}(1-a z)(1-b z)
      -z^{n+2}(1-a z^{-1})(1-b z^{-1})}{1-z^2}.
\]
These are invariant Laurent polynomials. Explicitly, set
$S_n(z)=z^n+z^{n-2}+\cdots+z^{-n}$ for $n\geq0$. Then
\[
\begin{aligned}
Q_0&=1-ab,\\
Q_1&=z+z^{-1}-(a+b),\\
Q_n&=S_n-(a+b)S_{n-1}+abS_{n-2}\quad(n\geq2).
\end{aligned}
\]
Since $S_n$ is monic of degree $n$ in $z+z^{-1}$, the
$Q_n$, $n\geq0$, form a basis of $\mathbb C[z+z^{-1}]$.

Normalize the characteristic function of each $x_nK$ to have
integral one. Equation~\eqref{rankone-polynomials} shows that
\[
\mathcal F(f)(z)=\int_X f(x)\frac{\Omega_\eta(x)}{d(z)}\,dx
\]
is a vector-space isomorphism
\[
C_c^\infty(X)^K\longrightarrow\mathbb C[z+z^{-1}].
\]
The integral is first taken for generic $z$; the formula on the
orbit basis extends it as a polynomial. Invariant integration and
the Hecke eigenfunction property give
\[
\mathcal F(h*f)=\widehat{h^\iota}(\eta)\mathcal F(f),
\qquad h^\iota(g)=h(g^{-1}),
\]
with the usual convolution convention. The involution $\iota$
is an automorphism of the commutative spherical Hecke algebra.
Surjectivity of \eqref{res} therefore implies that
$M=C_c^\infty(X)^K$ is cyclic over $\Hcal(G,K)$.

The integration pairing identifies $C^\infty(X)^K$ with the full
algebraic dual of $M$: the space $X/K$ is discrete, and elements of
$M$ have finite support on it. A character eigenspace in that dual
has dimension at most one, because a functional with a prescribed
Hecke eigencharacter is determined by its value on a cyclic
generator (the adjoint action again uses $\iota$).
Finally, $\dim\pi^K=1$ for an irreducible unramified representation,
and $\pi$ is generated by this line. Restriction to $\pi^K$ is
therefore injective on $\operatorname{Hom}_G(\pi,C^\infty(X))$
and takes values in one such Hecke eigenspace. This proves the bound.
\end{proof}

\begin{remark}
For the present pair, $a=q^{-5/2}$, $b=q^{-1/2}$ and
$Q_0=1-q^{-3}\ne0$. The proof above is independent of the
classical-Levi hypothesis in \cite[Theorem 6.3.2]{sake2013}.
The hypotheses of the criterion have been verified for this pair:
Proposition~\ref{odd-integral-inputs} establishes the integral
and measure assumptions, Proposition~\ref{spherical-root1}
computes the cocycle, and Proposition~\ref{surj} proves the
surjectivity of the restriction map.
\end{remark}

\begin{proposition}\label{unramified-result}
If the residue characteristic of $k$ is odd, the pair
$(\GG_2,\textbf{SL}_3)$ is a spherical pair of unramified
multiplicity one.
\end{proposition}
\begin{proof}
Proposition~\ref{odd-integral-inputs} verifies all the hypotheses
of the spherical-function formula, allowing arbitrary ramification
of $k/\mathbb Q_p$. Proposition~\ref{spherical-root1} gives its
normalized cocycle, and Proposition~\ref{surj} gives the
surjectivity of the Hecke restriction map. The Cartan lattice is
$\mathbb Z\gamma$ on the character side by \eqref{cartan-data}.
Theorem~\ref{uniform} therefore gives
\[
\dim\operatorname{Hom}_G(\pi,C^\infty(X))\leq1
\]
for every irreducible unramified $\pi$. By
Lemma~\ref{quadric-orbit}, $X=H\backslash G$, and smooth
Frobenius reciprocity identifies this space with
$\operatorname{Hom}_H(\pi,\mathbb C)$.
\end{proof}

\section{Failure of multiplicity one}\label{sec:failure}

We construct an irreducible unitarizable representation of
$G_2(k)$ with at least two independent $\mathrm{SL}_3(k)$-invariant
linear forms. This proves the second assertion of
Theorem~\ref{main-result}; the orbit identification needed below
was established in Lemma~\ref{quadric-orbit}.

\subsection{$G_{2}$ and its spherical subgroup $SL_{3}$}

We describe the split group $G_2$ using the split octonion
algebra, and its subgroup $\mathrm{SL}_3$ as a stabilizer.
For the stabilizer description, see \cite[\S 5.6]{gan2006}.

Let $\mathbb{O}$ be the split octonion algebra over $k$, we use Zorn's model of $\mathbb{O}$,
\[   \mathbb{O}=\{  \begin{pmatrix} a&u\\ w& b \end{pmatrix}\ :\ a,b\in k,\ \ \ u,w\in k^{3}   \} \]
Choose the convention,
\[   \text{Tr}\begin{pmatrix} a&u\\ w&b \end{pmatrix}=a+b,\ \ \ N\begin{pmatrix}a&u\\ w&b \end{pmatrix}=ab-u\cdot w  \]
The split group $G_{2}=\text{Aut}(\mathbb{O})$ preserves the trace and norm and hence it acts on
\[  V_{7}=\mathbb{O}_{0}=\text{ker}(\text{Tr})=\{ v(t,u,w)=\begin{pmatrix} t&u\\ w&-t \end{pmatrix} \}  \]
Define $q_{7}(v)=-N(v)$, in these coordinates
\[  q_{7}(t,u,w)=t^{2}+u\cdot w=t^{2}+u_{1}w_{1}+u_{2}w_{2}+u_{3}w_{3}   \]

We consider the $k$-points of the six-dimensional affine quadric:
\[ Y=\{ (t,u,w)\in k^{7}\ :\ q_{7}(t,u,w)=t^{2}+u_{1}w_{1}+u_{2}w_{2}+u_{3}w_{3}=1 \}    \]
For $v_0=\begin{pmatrix}1&0\\0&-1\end{pmatrix}$, we have
$q_7(v_0)=1$ and
$\operatorname{Stab}_{G_2(k)}(v_0)=\mathrm{SL}_3(k)$.
We use the right-action convention $v\cdot g=g^{-1}v$, so the
orbit of $v_0$ is $\mathrm{SL}_3(k)\backslash G_2(k)$.

Lemma~\ref{quadric-orbit} proves transitivity on all of $Y$,
including over fields with residue characteristic $2$. Hence
\[
Y\simeq\mathrm{SL}_3(k)\backslash G_2(k).
\]

\subsection{Weil representations}

We recall the Weil-representation conventions of
\cite[\S 3]{gan2006}. Fix a nontrivial continuous additive character
$\psi:k\to\mathbb C^\times$.

Let $(W,\langle-,-\rangle)$ be a two-dimensional symplectic space with a basis $\{e,f\}$ satisfying $\langle e,f\rangle=1$. This basis allows us to identify $Sp(W)(k)$ with $SL_{2}(k)$ and thus we have a $2$-fold cover $\widetilde{SL}(W)$ of $SL(W)$.

Let $(V,q)$ be a nondegenerate quadratic space of odd dimension,
and put $b_q(v,v')=q(v+v')-q(v)-q(v')$.
Then $W\otimes V$ has the alternating form
$(-,-)=\langle-,-\rangle\otimes b_q$. Then we can consider the Heisenberg group $H(W\otimes V)$ associated with $W\otimes V$. Now the group $SL(W)\times SO(V,q)$ acts naturally on $H(W\otimes V)$ as group automorphisms:
\[  g\cdot(x,t)=(g\cdot x,t)   \]
thus we may form the semi-direct product $\Gcal=(SL(W)\times SO(V,q))\ltimes H(W\otimes V)$.

We choose the Lagrangian subspace $L=f\otimes V\cong V$. We use the Schr\"{o}dinger model for the Weil representation $\w_{\psi,q}$ of $\tilde{\Gcal}=(\widetilde{SL}(W)\times SO(V,q))\ltimes H(W\otimes V)$ associated with a nontrivial additive character $\psi$ of $k$ and the isomorphism class of the quadratic space $(V,q)$. This model is realized on the space $\Sr(f\otimes V)=C^{\infty}_{c}(f\otimes V)$ of Schwartz functions on $f\otimes V$. The center of $H(W\otimes V)$ acts by the character $\psi$ and the action of the unipotent elements $n(b)=\begin{pmatrix}1&b\\ &1 \end{pmatrix}$ are given by:
\begin{equation}\label{eq1}
\w_{\psi,q}(n(b))\phi(x)=\psi(bq(x))\phi(x)
\end{equation}
the above realization of the representation $\w_{\psi,q}$ will be called the Schr\"{o}dinger model.

We now consider a special choice of $q$, let's consider the seven-dimensional quadratic vector space
\[  V_{7}=\mathbb{O}_{0},\ \ \ q_{7}=-N_{\mathbb{O}}|_{\mathbb{O}_{0}}   \]
with associated symmetric bilinear form
\[  b_{7}(v,v^{\prime})=q_{7}(v+v^{\prime})-q_{7}(v)-q_{7}(v^{\prime})   \]
The tensor product
\[   \Wb=W\otimes_{k} V_{7}   \]
has a symplectic form defined by
\[   \langle w\otimes v, w^{\prime}\otimes v^{\prime} \rangle_{\Wb}=\langle w,w^{\prime} \rangle_{W} b_{7}(v,v^{\prime})  \]
this is a nondegenerate alternating form.

Restricting the Weil representation $\w_{\psi,q_{7}}$ to $\widetilde{SL}_{2}(k)\times G_{2}(k)$ gives $ \Omega_{\psi,q_{7}}$ on $\widetilde{SL}_{2}(k)\times G_{2}(k)$ and $\Omega_{\psi,q_{7}}$ is realized on $\Sr(V_{7})$.

Write $\Omega=\Omega_{\psi,q_7}$ and let
$N_2=\{n(b):b\in k\}$ be the upper unipotent subgroup, identified
with its canonical lift to $\widetilde{\mathrm{SL}}_2(k)$.
For $\Phi\in\Sr(V_7)$, equation~\eqref{eq1} gives
\begin{equation}\label{eq2}
\Omega(n(b))\Phi(v)=\psi(bq_{7}(v))\Phi(v)
\end{equation}

For $(V_1,q_1)=(k,x\mapsto x^2)$, the Weil representation
$\w_1=\w_{\psi,q_1}$ has Schr\"{o}dinger model $\Sr(k)$.
We define
\begin{align*}
\Sr(k)^+&=\{f\in\Sr(k):f(-x)=f(x)\},\\
\Sr(k)^-&=\{f\in\Sr(k):f(-x)=-f(x)\}.
\end{align*}
and $\w_{1}^{+}=\w_{1}|_{\Sr(k)^{+}},\ \w_{1}^{-}=\w_{1}|_{\Sr(k)^{-}}$
\[ \w_{1}=\w_{1}^{+}\oplus \w^{-}_{1}  \]

The unipotent group action is given by
\[  \w^{\pm}_{1}(n(b))f(x)=\psi(bx^{2})f(x)  \]
we have
\begin{equation}\label{eq4}
(\w^{\pm}_{1})_{N_{2},\psi}\cong \Cb
\end{equation}
The isomorphism is given by $[f]\mapsto f(1)$.
Indeed, the twisted coinvariants are obtained by restriction to
the fiber $x^2=1$, and its even and odd function spaces are each
one-dimensional.

\subsection{An irreducible unitary representation of $G_{2}$ with two $SL_{3}$-periods}
We retain the character $\psi$ and the subgroup $N_2$ fixed above.

Fix a split torus $T\subset B$, we write $\alpha$ for the short simple root and $\beta$ for the long simple root. We introduce two maximal parabolic subgroups $P_{1}=\langle B,U_{-\beta}\rangle$ and $P_{2}=\langle B,U_{-\alpha} \rangle$.

Choose the identifications of the Levi subgroups $L_i(k)$ with
$\mathrm{GL}_2(k)$ as in \cite[\S 7.1]{gan2006}.
For an irreducible tempered representation $\sigma$ of
$\mathrm{GL}_2(k)$ and $s>0$, set
\[
I_{P_i}(\sigma,s)
=\operatorname{Ind}_{P_i(k)}^{G_2(k)}
  \bigl(\delta_{P_i}^{1/2}\sigma|\det|^s\bigr).
\]
Here $\operatorname{Ind}$ denotes unnormalized smooth induction.
Its unique irreducible quotient is denoted by $J_{P_i}(\sigma,s)$.
Put
\[
\tau=J_{P_2}\!\left(\mathrm{St}_{\mathrm{GL}_2},\tfrac12\right),
\qquad \pi=\tau^\vee.
\]
The representation $\tau$ is unitarizable: by
\cite[\S 7.9 and Proposition 7.10(i)]{gan2006}, it occurs as a
direct summand in the restriction to $G_2(k)$ of a unitarizable
minimal representation of the split group $\mathrm{Spin}_8(k)$.
Restricting the invariant positive-definite Hermitian form to this
summand proves the assertion. Its smooth contragredient $\pi$ is
also irreducible and unitarizable; equivalently,
$\tau^\vee\simeq\overline{\tau}$ via this Hermitian form.

\begin{proposition}(\cite[Proposition 8.1(ii)]{gan2006})\label{jacquet-quadric}
We have
\[   \Omega_{N_{2},\psi}\cong \Sr(Y)   \]
here $Y=\{ v\in V_{7}\ :\ q_{7}(v)=1 \}$.
\end{proposition}

\pf
The action of $N_{2}$ is given by
\begin{equation}\label{eq3}
\Omega(n(b))\Phi(v)=\psi(bq_{7}(v))\Phi(v)
\end{equation}
on the subset $Y=\{ v\in V_{7}\ :\ q_{7}(v)=1 \}$, this becomes multiplication by $\psi(b)$. Therefore the restriction map
\[  r:\ \Sr(V_{7})\longrightarrow \Sr(Y)   \]
factors through
\[  \Omega_{N_{2},\psi}\longrightarrow \Sr(Y)  \]
The full identification, including the kernel and surjectivity
assertions, is the case $a=1$ of
\cite[Proposition 8.1(ii)]{gan2006}, using
$Y\simeq\mathrm{SL}_3(k)\backslash G_2(k)$. Thus
\[
\Omega_{N_2,\psi}\simeq\Sr(Y).
\]
\epf

Write $M_\pm=\w_1^\pm\otimes\tau$.
For an irreducible genuine representation $\sigma$ of
$\widetilde{\mathrm{SL}}_2(k)$, its big theta lift $\theta(\sigma)$
is defined by the maximal $\sigma$-isotypic quotient of $\Omega$:
\[ q_{\sigma}:\ \Omega\twoheadrightarrow \sigma\otimes \theta(\sigma)   \]

\begin{proposition}(\cite[Theorem 9.1(c)]{gan2006})\label{theta-lifts}
Let $\sigma=\w^{+}_{1}$ or $\sigma=\w^{-}_{1}$ be the even and odd Weil representations of $\widetilde{SL}_{2}(k)$ and we write the maximal $\sigma$-isotypic quotient of $\Omega_{\psi,q_{7}}$ as $\sigma\otimes \theta(\sigma)$. Then
\begin{align*}
    \theta(\w^{+}_{1})&\cong \pi_{+} \oplus \tau \\
    \theta(\w_{1}^{-})&\cong \tau\oplus \pi_{-}
\end{align*}
here $\pi_{+}$ and $\pi_{-}$ are irreducible representations of $G_{2}$.
\end{proposition}

Composing $q_{\w^{\pm}_{1}}$ with projection onto $\tau$ gives,
\[  Q_{\pm}:\ \Omega\twoheadrightarrow \w^{\pm}_{1}\otimes \tau  \]
we define
\[  Q=(Q_{+},Q_{-}):\ \Omega\longrightarrow M_{+}\oplus M_{-}  \]

\begin{proposition}
$Q$ is a surjection
\[ Q:\ \ \  \Omega\twoheadrightarrow (\w_{1}^{+}\otimes \tau) \oplus (\w_{1}^{-}\otimes \tau) \]
\end{proposition}

\pf

Let $z$ be a lift of $-I$ to $\widetilde{SL}_{2}(k)$. By the torus action in \cite[\S 3.3]{gan2006}, $z$ acts on $\w_1$ by $(\w_1(z)f)(x)=c_\psi f(-x)$ for a nonzero scalar $c_{\psi}$. Thus $z$ acts on $M_{\pm }$ by $\pm c_{\psi}$ and the operators $\frac{1}{2}(1\pm c_{\psi}^{-1}z)$ project onto $M_{\pm}$. By equivariance, $\text{im}(Q)$ is stable under these operators. Each $Q_{\pm}$ is surjective, so $\text{im}(Q)$ contains both summands and hence $Q$ is surjective.

\epf

Right exactness of $(N_2,\psi)$-coinvariants, together with
Proposition~\ref{jacquet-quadric} and the two identities
$(\w_1^\pm)_{N_2,\psi}\simeq\mathbb C$ in~\eqref{eq4}, gives
\[  \Sr(Y)\twoheadrightarrow \tau\oplus \tau  \]

\begin{proposition}\label{failure-result}
The irreducible unitarizable representation $\pi=\tau^\vee$ satisfies
\[
\dim\operatorname{Hom}_{\mathrm{SL}_3(k)}(\pi,\mathbb C)\geq2.
\]
\end{proposition}

\pf

Taking smooth contragredients of
$\Sr(Y)\twoheadrightarrow\tau\oplus\tau$ gives an injection
$\pi\oplus\pi\hookrightarrow\Sr(Y)^\vee$.
Since $H=\mathrm{SL}_3(k)$ and $G=G_2(k)$ are unimodular, an
invariant measure on $Y=H\backslash G$ identifies this smooth dual
with the smooth induced representation $C^\infty(Y)$. Thus we have
two $G$-equivariant embeddings
$i_\pm:\pi\to C^\infty(Y)$ whose direct sum is injective.
Define
\[
\ell_\pm(v)=i_\pm(v)(v_0)\qquad(v\in\pi).
\]
These are $H$-invariant. If
$a\ell_++b\ell_-=0$, equivariance and transitivity on $Y$ imply
$a\,i_+(v)(v_0g)+b\,i_-(v)(v_0g)=0$ for all $g\in G$ and $v\in\pi$.
Hence $a i_++b i_-=0$, and injectivity of the direct-sum map forces
$a=b=0$. Therefore
\[
\dim\operatorname{Hom}_{\mathrm{SL}_3(k)}(\pi,\mathbb C)\geq2.
\]
\epf

\begin{proof}[Proof of Theorem~\ref{main-result}]
Proposition~\ref{unramified-result} proves the first assertion for
every finite extension of $\mathbb Q_p$ with $p$ odd.
Proposition~\ref{failure-result} proves the second assertion for
the irreducible unitarizable representation
\[
\pi=J_{P_2}\!\left(\mathrm{St}_{\mathrm{GL}_2},\tfrac12\right)^\vee.
\]
As an irreducible admissible unitarizable representation, $\pi$
is the smooth-vector representation of its irreducible unitary
Hilbert completion. Thus the second assertion also contradicts
Assumption~\ref{multiplicity-one}, as required.
\end{proof}

\section*{Declaration of generative AI use}
The negative example was obtained using ChatGPT-6 Astra.
Subsequently, ChatGPT-6 Astra and the OSVerify verification
framework \cite{osv}, with ChatGPT-6 Astra, were used to review
the output and improve the writing. Further revisions, including assistance with proof development,
reference checking, and LaTeX editing, were prepared with OpenAI
Codex. The author is responsible for reviewing the final arguments
and for the correctness of this paper.

\bibliography{reference}
\bibliographystyle{alphaurl}

\end{document}